\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Non-bipartite graphs whose fully active cop number exceeds the cop number}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}

\newcommand{\cart}{\mathbin{\square}}
\newcommand{\ca}{c_a}
\newcommand{\csa}{c_{SA}}
\newcommand{\file}[1]{\texttt{#1}}

\title[Fully active cops on non-bipartite graphs]{Non-bipartite graphs whose fully active cop number exceeds the cop number}
\author{Dylan Ireland}
\date{January 2027}
\subjclass[2020]{05C57, 91A24, 91A43}
\keywords{cops and robbers, fully active cop number, blowup of a graph, pursuit-evasion game}

\begin{document}

\begin{abstract}
In the fully active version of the game of cops and robbers, every cop and the robber must move to an adjacent vertex on
every turn. Gromovikov, Kinnersley and Seamone asked whether the number of cops that are needed in this game is at most
the usual cop number for every graph that is not bipartite. The answer is no: this is contained in a theorem of Ellison from 2019, which uses other terms. We give other examples that are small and easy to describe. Take the Cartesian product of
two complete graphs with $m$ and $n$ vertices, where $m,n\ge 3$, and replace every vertex by $t\ge 2$ independent copies.
If $t\ge 3$ or $\max(m,n)\ge 4$, then the resulting graph is connected and not bipartite, its cop number is $2$, and its
fully active cop number is $3$. The smallest example in this family has $24$ vertices. For $t\ge 3$ the result is closely
related to recent work of Chih and Scull on a game in which the robber may step onto a cop without being caught: we show that
the fully active cop number of a blowup with sufficiently many copies is the cop number of their game on the original graph.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The two games}
All graphs in this paper are finite, simple and undirected, and have at least two vertices. In the game of \emph{cops and robbers}, introduced by
Nowakowski and Winkler \cite{NW} and by Quilliot \cite{Q}, some cops first choose vertices of a connected graph $G$, and then
the robber chooses a vertex. Several cops may be on the same vertex. After that the two sides take turns, and the cops begin. On their turn each
cop moves to an adjacent vertex or stays where she is, and on his turn the robber does the same. Everybody sees everything.
The cops win if at some time a cop and the robber are on the same vertex, and the robber wins if this never happens. The
\emph{cop number} $c(G)$ is the least number of cops that can force a win.

Gromovikov, Kinnersley and Seamone \cite{GKS} studied the \emph{fully active} game. It has the same rules, except that nobody may
stay: on every turn each cop, and then the robber, must move to an adjacent vertex. The least number of cops that can force a win
in this game is the \emph{fully active cop number} $\ca(G)$. The obligation to move can hurt either side. They proved
\cite[Theorem 3.1]{GKS} that
\[
c(G)-1\le\ca(G)\le2c(G),
\]
and that both bounds are attained. The examples with $\ca(G)>c(G)$ that they knew are all bipartite, and they wrote that ``it is not
unreasonable to suspect'' that this is necessary. Their Question 2 is:
\begin{quote}
Is $\ca(G)\le c(G)$ for every non-bipartite graph $G$?
\end{quote}

\subsection{The result}
The answer is no. It is contained in a paper of Ellison \cite{El} that appeared in 2019: for every $p\ge2$ there is a connected graph with cop number $p$ and
fully active cop number $2p-1$ \cite[Proposition 3]{El}. The games are described there by graphs with and without loops. The graphs contain complete graphs with $2p$ vertices, so they are not
bipartite, and for $p=2$ one gets $c=2$ and $\ca=3$. We read this in Ellison's thesis \cite{ElT}, whose first chapter has the same content. The first version of this note, of 1 January 2027, did not know it
and presented the answer as new. What we add are explicit small examples with a short complete proof.

The \emph{Cartesian product} $K_m\cart K_n$ of two complete graphs is the graph of the moves of a rook on a board
with $m$ rows and $n$ columns: its vertices are the pairs $(i,j)$ with $0\le i<m$ and $0\le j<n$, and two different pairs are
adjacent if they have the same first or the same second coordinate. The \emph{$t$-blowup} $H^{(t)}$ of a graph $H$ is obtained by replacing every vertex $v$
by $t$ pairwise non-adjacent \emph{copies} and joining every copy of $v$ with every copy of $w$ whenever $vw$ is an edge of $H$. As in
\cite{GKS} we call $v$ the \emph{shadow} of its copies.

\begin{theorem}\label{thm:main}
Let $m,n\ge3$, and let $t\ge3$, or $t=2$ and $\max(m,n)\ge4$. Then the graph $G=(K_m\cart K_n)^{(t)}$ is connected and
not bipartite, and
\[
c(G)=2,\qquad \ca(G)=3 .
\]
\end{theorem}

The smallest graph in the theorem is $(K_3\cart K_4)^{(2)}$. It has $24$ vertices, and each of them has $10$ neighbors. The next one is
$(K_3\cart K_3)^{(3)}$ with $27$ vertices of degree $12$.

The idea is simple. Two copies of the same vertex are not adjacent, and they have the same neighbors. In the usual game two cops win as
follows. One of them gets to a copy of the robber's shadow, and then she waits. As soon as the robber moves, she catches him, and
the other cop forces him to move. In the fully active game a cop cannot wait. The robber can hide
from her on another copy of the vertex on which she stands, because she has to leave.

\subsection{Earlier work}
Blowups are used already in \cite[Theorem 3.3]{GKS}, where it is shown that blowups of products of trees attain the upper bound $2c(G)$. Those
graphs are bipartite. Lemma 3.2 of \cite{GKS}, a special case of a theorem of Schr\"oder \cite{Sch}, says that
\begin{equation}\label{eq:lemma32}
c(H^{(t)})=c(H)\qquad\text{if $H$ is connected and }c(H)\ge2 .
\end{equation}

Chih and Scull \cite{CS} introduced the \emph{sneaky-active} game. Everybody has to move, and only a cop who moves onto the robber's
vertex catches him; if the robber moves onto a cop, nothing happens. Let $\csa(H)$ be the least number of cops that can force a win. They
proved \cite[Proposition 6.18 and Theorem 6.19]{CS} that $\csa(K_m\cart K_n)=3$ for all $m,n\ge3$. They note that $\ca\le\csa$, but they
do not discuss Question 2. In Section \ref{sec:link} we show that $\ca(H^{(t)})=\csa(H)$ as soon as $t\ge\csa(H)$.
With their theorem and \eqref{eq:lemma32} this gives Theorem \ref{thm:main} for $t\ge3$. So for $t\ge3$ the robber's strategy on the
shadows is in essence theirs, and the step from their game to blowups is what we add. The case $t=2$ is not obtained in
this way. We give direct and complete proofs for all cases, which do not use \cite{CS} or \eqref{eq:lemma32}.

Of the other questions in \cite{GKS}, Question 1 is about planar graphs; Das and Gahlawat \cite{DG} showed that four fully active cops suffice
there. For directed graphs there is no general relation between the two cop numbers: Khatri et al.\ \cite{KKK} note that a directed cycle of length $n$ has cop
number $2$ and fully active cop number $\lceil n/2\rceil$.

\section{The usual game: two cops}

From now on let $m,n\ge3$, $H=K_m\cart K_n$, $t\ge1$ and $G=H^{(t)}$. We write $N(v)$ for the set of neighbors of $v$ in $H$. A vertex of $H$ is
never in its own set $N(v)$. Two vertices of $G$ are adjacent exactly if their shadows are adjacent in $H$. The graph $H$ is connected and contains triangles. Hence $G$ is
connected, because every vertex of $H$ has a neighbor, and it contains triangles, so it is not bipartite. Permutations of the first
coordinates and of the second coordinates are symmetries of $H$, and if $m=n$, so is the exchange of the two coordinates. In general the exchange
turns $K_m\cart K_n$ into $K_n\cart K_m$.

\begin{lemma}\label{lem:passive}
$c(G)=2$ for all $m,n\ge3$ and $t\ge1$.
\end{lemma}

\begin{proof}
\emph{One cop does not win.} Let $u$ and $w$ be different vertices of $G$. We claim that $u$ itself or a neighbor of $u$ is neither equal
nor adjacent to $w$. This is clear if $u$ and $w$ are not adjacent. If they are adjacent, we may assume that their shadows are $(a,b)$ and $(a,c)$ with $b\ne c$.
Let $a'\ne a$. A copy of $(a',b)$ is adjacent to $u$, and it is neither equal nor adjacent to $w$, because $(a',b)$ and $(a,c)$ differ in
both coordinates. So the robber can start on a vertex that is neither equal nor adjacent to the vertex of the cop, and after each of her
moves he can again reach such a vertex or stay on one.

\emph{Two cops win.} They start on copies of $(0,0)$ and $(1,1)$. If the robber is next to a cop or on her vertex, he is caught at once. Otherwise
his shadow is $(0,0)$, $(1,1)$ or $(x,y)$ with $x,y\ge2$.

Case A: a cop $P$ is on a copy of the robber's shadow $v$, the cops are to move, and the other cop $Q$ can move to a neighbor of $v$. Then $P$ stays and $Q$
makes this move. If the robber stays, $Q$ catches him. If he moves, he moves to a neighbor of his vertex. This is also a neighbor of
the vertex of $P$, and $P$ catches him. Case A covers the robber's shadows $(0,0)$ and $(1,1)$, because $(0,1)$ is adjacent to both of them.

Case B: the robber's shadow is $(x,y)$ with $x,y\ge2$. The cops move to copies of $(x,0)$ and $(1,y)$. Both are adjacent to the robber,
so he must move. The shadows $(x,j)$ with $j\ne0$ are adjacent to $(x,0)$, and the shadows $(i,y)$ with $i\ne1$ are adjacent to $(1,y)$. So
he is caught unless he moves to another copy of $(x,0)$ or of $(1,y)$. The vertex $(1,0)$ is adjacent to both $(x,0)$ and $(1,y)$. So the cop
whose shadow is now different from his can move to a copy of $(1,0)$, which is adjacent to him, and we are in Case A.
\end{proof}

\section{The fully active game: three cops win}

\begin{lemma}\label{lem:three}
$\ca(G)\le3$ for all $m,n\ge3$ and $t\ge1$.
\end{lemma}

\begin{proof}
On the shadows this is the strategy of \cite[Theorem 6.19]{CS}. We only follow shadows. If the shadow of a cop is adjacent to the shadow of
the robber and the cops are to move, she can move to his vertex and catch him.

The cops $C_1,C_2,C_3$ start on copies of $(0,0)$, $(1,1)$, $(2,2)$. If the robber's shadow is not adjacent to one of
these, it is one of the three, and by symmetry we may assume that it is $(2,2)$, or it is $(x,y)$ with $x,y\ge3$.

\emph{The robber's shadow is $(2,2)$.} The cops move to $C_1=(0,2)$, $C_2=(0,1)$, $C_3=(2,1)$. The robber has to move. If he goes to
$(2,j)$ with $j\ne1,2$, he is next to $C_3$. If he goes to $(2,1)$, he is next to $C_2$. If he goes to $(i,2)$ with $i\ne0,2$, he is next to
$C_1$. If he goes to $(0,2)$, he is next to $C_2$. In all cases he is caught.

\emph{The robber's shadow is $(x,y)$ with $x,y\ge3$.} The cops move to $C_1=(x,0)$, $C_2=(1,y)$, $C_3=(2,y)$. The shadows $(x,j)$ with
$j\ne0,y$ are adjacent to $C_1$, the shadows $(i,y)$ with $i\ne1,x$ are adjacent to $C_2$, and $(1,y)$ is adjacent to $C_3$. So he must go to a copy of $(x,0)$.
Then the cops move to $C_1=(0,0)$, $C_2=(0,y)$, $C_3=(x,y)$. The robber has to move again. The shadows $(x,j)$ with $j\ne0,y$ are
adjacent to $C_3$, $(x,y)$ is adjacent to $C_2$, the shadows $(i,0)$ with $i\ne0,x$ are adjacent to $C_1$, and $(0,0)$ is adjacent to $C_2$. He is caught.
\end{proof}

\section{The fully active game: two cops lose}

Now two cops play the fully active game on $G$, and $t\ge2$. We describe a position in which the cops are to move by the shadows: $v$ is the shadow of
the robber, and $p$ and $q$ are the shadows of the cops.

\begin{lemma}\label{lem:copies}
Suppose that the cops are to move, that no cop is on the robber's vertex, and that $p,q\notin N(v)$. Then no cop catches the robber on this turn. Let
$p'$ and $q'$ be the shadows of the cops after their move, and let $u\in N(v)$ with $p',q'\notin N(u)$. If $t\ge3$, or if $p'$ and $q'$ are not both equal to $u$,
then the robber can move to a copy of $u$ on which there is no cop.
\end{lemma}

\begin{proof}
A cop who catches the robber on her turn comes from a neighbor of his vertex, and the shadow of this neighbor is in $N(v)$. All copies of $u$ are
adjacent to the robber's vertex. At most two of them are occupied, and at most one if $p'$ and $q'$ are not both equal to $u$.
\end{proof}

After the robber's move the assumptions of the lemma hold again, with $u$, $p'$, $q'$ in the place of $v$, $p$, $q$. So we only have to show that he
always finds such a vertex $u$.

\begin{lemma}\label{lem:big}
Let $\max(m,n)\ge4$.
\begin{enumerate}
\item[(a)] For all $p,q$ there is a vertex $v$ of $H$ such that $p,q\notin N(v)$ and not $p=q=v$.
\item[(b)] Let $p,q\notin N(v)$, $p'\in N(p)$ and $q'\in N(q)$. Then there is $u\in N(v)$ such that $p',q'\notin N(u)$ and not $p'=q'=u$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $p=q$, take a vertex $v$ that differs from $p$ in both coordinates. If $p\ne q$ and they are not adjacent, take $v=p$. If they are adjacent, they agree in one coordinate. Take $v$
with another value of this coordinate and with a value of the other coordinate that is different from those of $p$ and $q$.

(b) By symmetry we may assume that $v=(0,0)$ and $n\ge4$. Then $N(v)$ consists of the set $A$ of the vertices $(0,j)$ with $j\ne0$ and the set $B$ of the
vertices $(i,0)$ with $i\ne0$. They have $n-1\ge3$ and $m-1\ge2$ elements. Since $p,q\notin N(v)$, no cop can move to $v$, so
$p',q'\ne v$. We call a vertex of $N(v)$ \emph{blocked} by a cop if it is adjacent to her shadow.
\begin{itemize}
\item A cop on $(0,b)\in A$ blocks all of $A$ except $(0,b)$ itself, and nothing in $B$.
\item A cop on $(a,0)\in B$ blocks all of $B$ except $(a,0)$ itself, and nothing in $A$.
\item A cop on $(a,b)$ with $a,b\ne0$ blocks exactly $(a,0)$ and $(0,b)$.
\end{itemize}
If $p',q'\in A$, take any $u\in B$. If $p',q'\in B$, take any $u\in A$. If one of them is in $A$ and the other one in $B$, take for $u$ the one in
$A$. If exactly one of them is in $A$ and the other one is $(a,b)$ with $a,b\ne0$, take $u\in B$ with $u\ne(a,0)$. If exactly one of them is in
$B$ and the other one is $(a,b)$ with $a,b\ne0$, take $u\in A$ with $u\ne(0,b)$. If none of them is in $A\cup B$, they block at most two of the at least three elements of
$A$. Take for $u$ another one. In all cases $u$ is not blocked, and at most one cop is on a copy of $u$.
\end{proof}

For $m=n=3$ part (b) fails: if $v=(0,0)$ and the cops move to $(1,2)$ and $(2,1)$, then all four neighbors of $v$ are blocked. The robber has to look
one step ahead. We write the coordinates as elements $0,1,-1$ of the field with three elements, so that vertices can be added and subtracted. We call a
position $(v;p,q)$ \emph{safe} if
\begin{enumerate}
\item[(S1)] $p,q\notin N(v)$, and
\item[(S2)] $p=v$, or $q=v$, or $q-v\ne\pm(p-v)$.
\end{enumerate}

\begin{lemma}\label{lem:small}
Let $m=n=3$.
\begin{enumerate}
\item[(a)] For all $p,q$ there is a vertex $v$ such that $(v;p,q)$ is safe.
\item[(b)] If $(v;p,q)$ is safe, $p'\in N(p)$ and $q'\in N(q)$, then there is $u\in N(v)$ such that $(u;p',q')$ is safe.
\end{enumerate}
\end{lemma}

\begin{proof}
The translations, the exchange of the coordinates and the change of the sign of one coordinate are symmetries of $H$, and they preserve safe positions.

(a) If $p=q$, or if $p\ne q$ are not adjacent, take $v=p$. If $p$ and $q$ are adjacent, we may assume that $p=(0,0)$ and $q=(0,1)$. Take
$v=(1,-1)$. Both cops differ from it in both coordinates, which gives (S1). We have $p-v=(-1,1)$ and $q-v=(-1,-1)$, which gives (S2).

(b) We may assume that $v=(0,0)$. As before, no cop can move to $v$. So each of $p'$ and $q'$ is in $N(v)=\{(0,\pm1),(\pm1,0)\}$ or in
$D=\{(a,b):a,b=\pm1\}$.

\emph{Case 1: $p',q'\in N(v)$.} We may assume that $p'=(0,1)$.
If $q'=(0,1)$, take $u=(0,1)$. Both cops are on $u$.
If $q'=(0,-1)$, take $u=(1,0)$. It differs from both cops in both coordinates, and $p'-u=(-1,1)$, $q'-u=(-1,-1)$.
If $q'=(\pm1,0)$, take $u=(0,1)=p'$. It is not adjacent to $q'$, and (S2) holds because $p'=u$.

\emph{Case 2: exactly one of them is in $N(v)$.} We may assume that $p'=(0,1)$ and $q'=(a,b)\in D$.
If $b=-1$, take $u=(0,1)=p'$. It differs from $q'$ in both coordinates.
If $b=1$, take $u=(-a,0)$. It differs from both cops in both coordinates. Moreover $p'-u=(a,1)$ and $q'-u=(2a,1)=(-a,1)$, and
$(-a,1)\ne\pm(a,1)$.

\emph{Case 3: $p',q'\in D$.} A cop on $v$ would have moved to $N(v)$. So by (S1) also $p,q\in D$. Each cop has changed the sign of exactly one of
her coordinates. By (S2), $q\ne\pm p$. So $p$ and $q$ differ in the sign of exactly one coordinate, that is, the products of the two
coordinates are different for $p$ and $q$. Both products have changed their sign, so they are different for $p'$ and $q'$ too. Hence $p'$ and $q'$ also differ in exactly one
coordinate, and by symmetry we may assume that $p'=(a,b)$ and $q'=(a,-b)$. Take $u=(-a,0)$. It differs from both cops in both coordinates, and
$p'-u=(-a,b)$, $q'-u=(-a,-b)$. These are neither equal nor negatives of each other, so (S2) holds.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:main}]
By Lemmas \ref{lem:passive} and \ref{lem:three} it remains to show that two fully active cops do not win on $G$. If $\max(m,n)\ge4$ and $t\ge2$, the robber starts on a copy of the vertex $v$ of Lemma
\ref{lem:big}(a) without a cop; there is one because the cops are not both on copies of $v$. After every move of the cops he moves to a copy of the vertex $u$ of Lemma \ref{lem:big}(b) without a cop. By Lemma \ref{lem:copies} this is
possible, and he is never caught. If $m=n=3$ and $t\ge3$, he does the same with Lemma \ref{lem:small}. Here there is always a free copy because $t\ge3$.
\end{proof}

\section{Blowups and the sneaky-active game}\label{sec:link}

Here $H$ is any connected graph with at least two vertices.

\begin{proposition}\label{prop:link}
We have $\ca(H^{(t)})\le\csa(H)$ for all $t\ge1$, and $\ca(H^{(t)})=\csa(H)$ for all $t\ge\csa(H)$.
\end{proposition}

\begin{proof}
Every move in $H^{(t)}$ gives a move of the shadows in $H$, and every move of a shadow can be lifted to a move in $H^{(t)}$ that ends on any chosen copy.

Let $k=\csa(H)$. In the fully active game on $H^{(t)}$ let $k$ cops follow with their shadows a winning strategy for the sneaky-active game on $H$, against the
shadow of the robber. At some turn the strategy moves the shadow of a cop from a neighbor of the robber's shadow onto the robber's shadow.
Then this cop can move onto the vertex of the robber itself. So he is caught at this turn, if not before.

Now let $t\ge k$, and let $k-1$ cops play on $H^{(t)}$. In the sneaky-active game on $H$ the robber can escape from $k-1$ cops forever. Let his
shadow follow such a strategy against the shadows of the cops, and let him always choose a copy without a cop. There is one, since $t>k-1$. If a cop
moved onto his vertex, then her shadow would move onto his shadow, and this would be a capture in the sneaky-active game on $H$. So he is never caught.
\end{proof}

Chih and Scull show that $\csa$ does not change under foldings of a graph. Since $H^{(t)}$ can be folded onto $H$, one has
$\csa(H^{(t)})=\csa(H)$. The proposition says that for large $t$ the fully active game on $H^{(t)}$ needs the same number of cops.

It follows that a connected non-bipartite graph $H$ with $2\le c(H)<\csa(H)$ always leads to a negative answer to Question 2: by
\eqref{eq:lemma32} and Proposition \ref{prop:link} the graph $H^{(t)}$ with $t\ge\csa(H)$ has $\ca(H^{(t)})>c(H^{(t)})$. Conversely, every connected
non-bipartite graph $G$ with $\ca(G)>c(G)$ has this property itself, because $\ca(G)\le\csa(G)$, and because $c(G)=1$ implies $\ca(G)=1$ by
\cite[Proposition 2.2]{GKS}.

\section{Computations}\label{sec:comp}

The proofs do not use a computer. Nothing in this section is used in them. The programs solve the games completely: starting from the positions in which
the robber is caught, they find all positions from which the cops can force a win.

The program \file{verify.py} tests Lemmas \ref{lem:big} and \ref{lem:small} for $3\le m\le n\le6$ in all positions, and it computes $c$ and
$\ca$ for the following blowups of $K_m\cart K_n$.
\begin{center}
\begin{tabular}{lccccccccccc}
\toprule
$m,n$ & $3,3$ & $3,3$ & $3,3$ & $3,3$ & $3,4$ & $3,4$ & $3,4$ & $3,5$ & $3,5$ & $4,4$ & $4,4$\\
$t$ & $1$ & $2$ & $3$ & $4$ & $1$ & $2$ & $3$ & $1$ & $2$ & $1$ & $2$\\
\midrule
$c$ & $2$ & $2$ & $2$ & $2$ & $2$ & $2$ & $2$ & $2$ & $2$ & $2$ & $2$\\
$\ca$ & $2$ & $2$ & $3$ & $3$ & $2$ & $3$ & $3$ & $2$ & $3$ & $2$ & $3$\\
\bottomrule
\end{tabular}
\end{center}
In particular the case $m=n=3$, $t=2$ has to be excluded in Theorem \ref{thm:main}. The program \file{check.cpp}, called by \file{run\_check.sh}, is written
independently in another language. It confirms the values for $m=n=3$ with $t=2$ and for $m=3$, $n=4$, $t=2$, and for $m=n=3$ with $t=3,4$ it confirms that two cops win the usual game and lose the fully active game.

The program \file{scan.cpp} reads a list of graphs, made by the program \file{geng} of McKay and Piperno \cite{MP}, and finds out for each graph whether two
cops win the usual game and whether two cops win the fully active game. For all connected graphs with $3$ to $10$ vertices, among them
$11716571$ graphs with $10$ vertices, the two answers are the same. So a graph with $c(G)=2$ and $\ca(G)>2$ has at least $11$ vertices, whether it is
bipartite or not.

The program \file{shadow.cpp} looks for connected non-bipartite graphs $H$ with $c(H)=2$ and $\csa(H)\ge3$, which give examples by Section \ref{sec:link}. Among
the graphs with at most $9$ vertices there are exactly two. Both have $9$ vertices and are $4$-regular. One is $K_3\cart K_3$. The other one has the code
\file{HEhethk} in the format graph6, and \file{verify.py} finds $c=2$ and $\ca=3$ for its $3$-blowup.

We do not know the smallest non-bipartite graph with $\ca(G)>c(G)$. By the result of Ellison \cite{El} the difference $\ca(G)-c(G)$ can be arbitrarily large for non-bipartite graphs. We do not know whether
the upper bound $\ca(G)=2c(G)$ is attained by a non-bipartite graph.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.


\begin{thebibliography}{9}

\bibitem{CS}
T. Chih and L. Scull, \emph{Cops and robbers: a $\times$-homotopy invariant variant}, preprint, 2026.
\url{https://arxiv.org/abs/2603.13192}

\bibitem{DG}
S. Das and H. Gahlawat, \emph{On the cop number of string graphs}, Electron. J. Combin. \textbf{32} (2025), no. 4, Paper P4.8.
\url{https://doi.org/10.37236/13317}

\bibitem{El}
D. Ellison, The impact of loops on the game of cops and robbers on graphs, \emph{Discrete Math.} \textbf{342} (2019), 917-925.
\href{https://doi.org/10.1016/j.disc.2018.10.010}{doi:10.1016/j.disc.2018.10.010}.

\bibitem{ElT}
D. Ellison, Cops, robbers and firefighters on graphs, PhD thesis, RMIT University, Melbourne.
\url{https://research-repository.rmit.edu.au/articles/thesis/_/27582003}.


\bibitem{GKS}
I. Gromovikov, W. B. Kinnersley and B. Seamone, \emph{Fully active cops and robbers}, Australas. J. Combin. \textbf{76} (2020),
248-265. \url{https://arxiv.org/abs/1808.06734}

\bibitem{KKK}
D. Khatri, N. Komarov, A. Krim-Yee, N. Kumar, B. Seamone, V. Virgile and A. Xu, \emph{A study of cops and robbers in oriented
graphs}, preprint, 2018. \url{https://arxiv.org/abs/1811.06155}

\bibitem{MP}
B. D. McKay and A. Piperno, \emph{Practical graph isomorphism, II}, J. Symbolic Comput. \textbf{60} (2014), 94-112.
\url{https://doi.org/10.1016/j.jsc.2013.09.003}

\bibitem{NW}
R. Nowakowski and P. Winkler, \emph{Vertex-to-vertex pursuit in a graph}, Discrete Math. \textbf{43} (1983), 235-239.
\url{https://doi.org/10.1016/0012-365X(83)90160-7}

\bibitem{Q}
A. Quilliot, \emph{Th\`ese d'\'Etat}, Universit\'e de Paris VI, 1983.

\bibitem{Sch}
B. S. W. Schr\"oder, \emph{The copnumber for lexicographic products and sums of graphs}, Contrib. Discrete Math. \textbf{9} (2014),
no. 2, 45-49. \url{https://doi.org/10.55016/ojs/cdm.v9i2.62306}

\end{thebibliography}
\end{document}